\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=156mm,height=238mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{RGB}{25,67,96}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Rui Hao},
pdftitle={CGI 93 — Fourth-Harmonic Radiation Can Cancel Above Threshold in the One-Dimensional Pure-Power NLS}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\gp}{\gamma_{\rm pr}}
\newcommand{\gT}{\gamma_4}

\newcommand{\eqcm}[1]{\cite[(#1)]{CM}}
\newcommand{\D}{\mathcal D}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\dec}[1]{\mathord{\text{\normalfont\ttfamily #1}}}
\numberwithin{equation}{section}
\title[CGI 93 --- Fourth-harmonic cancellation in NLS]{CGI 93 --- Fourth-Harmonic Radiation Can Cancel\\
Above Threshold in the One-Dimensional\\ Pure-Power NLS}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the ninety-third paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
The even fourth-harmonic radiation amplitude of a solitary wave in
the one-dimensional focusing pure-power nonlinear Schr\"odinger equation
vanishes for some power in $(4.95011,4.95012)$. We use the spectral
hypotheses of Cuccagna and Maeda. At standing-wave frequency one we
also certify a nonzero value for internal frequency $2/7$. Neither result
requires monotonicity. Strict decrease of the internal frequency gives
discreteness of the zeros throughout the fourth-harmonic interval.
\end{abstract}
\maketitle

\section{Two results in the fourth-harmonic regime}
An internal oscillation of frequency $2/7$ has third harmonic $6/7$,
below the radiation threshold $1$, and fourth harmonic $8/7$, above it.
At a power realizing this frequency, four signed contributions of total
absolute size about $46{,}486.5$ leave a sum of only $0.110794$.
A small change in the power makes the sum vanish while the channel
remains open.

Consider the equation and its frequency-one standing wave
\begin{equation}\label{nls}
 \ii u_t+u_{xx}+|u|^{p-1}u=0,\qquad
 u=e^{\ii t}\phi,\qquad
 \phi(x)=\left(\frac{p+1}{2}\sech^2\frac{(p-1)x}{2}\right)^{1/(p-1)} .
\end{equation}
Cuccagna and Maeda \cite[Proposition 1.6]{CM} proved discreteness of
the exceptional powers at the third harmonic and left the fourth case open.
We use the spectral statements of Cuccagna and Maeda
\cite[Proposition 1.2]{CM}. In particular, for $4<p<5$ there is a unique
positive gap frequency $\lambda(p)\in(0,1)$, its eigenspace is simple,
and there are no embedded eigenvalues above the threshold. We work on
\[
 \D=\{p\in(4,5):1/4<\lambda(p)<1/3\}
\]
with the even mode. The signed pairing $\gT$ of the source with the wave is defined in
\eqref{gamma}. The scattering wave has unit cosine amplitude and is
oriented by $g_1(0)>0$ wherever the numerical signs are compared.

\begin{theorem}[A nonzero value]\label{main}
Let $P=[p_-,p_-+10^{-34}]$, where
\[
 p_-=\dec{4.9481773840110627433964992603562584}.
\]
There exists $p_*\in P$ with $\lambda(p_*)=2/7$. Every such $p_*$ satisfies
\[
 \dec{0.110793977509932004379986}\le \gT(p_*)\le
 \dec{0.110793977509932004439327}.
\]
\end{theorem}
\begin{theorem}[A zero]\label{zero}
The interval $[4.950,4.951]$ lies in $\D$.
On a single continuous choice of the unit even wave,
$\gT(4.95011)>0$ and $\gT(4.95012)<0$. Hence the even fourth-harmonic
pairing vanishes at some $p_0\in(4.95011,4.95012)$.
\end{theorem}
Neither theorem assumes monotonicity of $\lambda$. The zero concerns the
amplitude of one harmonic. Its multiplicity, the number of zeros and the
dynamics at a zero remain open here.

\section{The source from the equation}\label{source}
Write $q=p-1$, $A=(p+1)/2$, $B=q/2$, $Q=\phi^q$,
$\sigma_3=\diag(1,-1)$. For $j\ge1$ put
\begin{equation}\label{K}
 K_j=\sigma_3(H-j\lambda)
 =-\partial_x^2 I+\diag(1-j\lambda,1+j\lambda)
       -Q\begin{pmatrix}A&B\\B&A\end{pmatrix}.
\end{equation}
Here $H$ is the operator in \eqcm{3.16}. For the pure powers in the profile
of \eqcm{3.32}, let $X_j=(a_j,b_j)^t=(\xi_{(j,0)},\xi_{(0,j)})^t$ with
real coefficients. The eigenvector in real and imaginary coordinates
is $(a_1+b_1,\ii(a_1-b_1))^t$. Thus \cite[(2.8), (3.17)--(3.20)]{CM} give
\begin{equation}\label{norm}
 K_1X_1=0,\qquad \int_{\R}(a_1^2-b_1^2)\dd x=\tfrac12.
\end{equation}
Set $a=\sum_{j=1}^3 a_jz^j$ and $b=\sum_{j=1}^3 b_jz^j$. At $\phi>0$
the nonlinearity in \eqref{nls} is locally $u^A\bar u^B$.
To extract a pure coefficient, treat the perturbation and its conjugate
as independent formal variables and put $\bar z=0$. This gives
\begin{equation}\label{sourceformula}
 G_{m,+}=\sum_{\ell=2}^m\phi^{p-\ell}
 \sum_{i=0}^{\ell}\binom Ai\binom B{\ell-i}[z^m]a^i b^{\ell-i},
 \qquad G_{m,-}=G_{m,+}\big|_{A\leftrightarrow B}.
\end{equation}
The time derivative with $\dot z=-\ii\lambda z$ contributes $j\lambda$
and $-j\lambda$ in the two equations. The correction proportional to
$|z|^2z$ raises both exponents by one. Mixed monomials therefore
cannot contribute. With $G_j=(G_{j,+},G_{j,-})^t$, this yields
$K_jX_j=G_j$ for $j=2,3$. We use the full even decaying solutions,
which are unique since $2\lambda,3\lambda$ lie in the gap and differ
from $\lambda$. This agrees with \cite[(3.8), (3.12), (3.21)]{CM}.

Let $P_\ell$ denote the polarized degree-$\ell$ Taylor term, including
$1/\ell!$. Abbreviate $P_\ell(X_i,\ldots)$ by $P_\ell(i,\ldots)$. Then
\begin{align}
 G_2&=P_2(1,1),\qquad G_3=2P_2(1,2)+P_3(1,1,1),\nonumber\\
 G_4&=\underbrace{2P_2(1,3)+P_2(2,2)}_{Q_4}
        +3P_3(1,1,2)+P_4(1,1,1,1).\label{split}
\end{align}
In particular, $X_3$ already contains the contribution through $X_2$.
For the first component we find
\begin{align*}
 (Q_4)_+=\frac{q\phi^{p-2}}8\big[&
 (p+1)(2a_1a_3+2a_1b_3+2b_1a_3+a_2^2+2a_2b_2)\\
 &+(p-3)(2b_1b_3+b_2^2)\big].
\end{align*}
Both \cite[(3.33)]{CM} and \cite[p.~15]{CMv} print $q/4$ in place of
$q/8$ in front of this bracket. Under the profile convention in those
texts, the coefficient of $\phi^{p-2}a_2^2$ is
$\binom A2=q(p+1)/8$ by \cite[(3.3), (3.7)]{CM}. The cross terms
already count both orders. The cubic and quartic Taylor groups agree
with \eqref{sourceformula}. We therefore also evaluate the printed
expression $G_4+Q_4$ with the same lower profiles. This comparison uses
the stated definitions. The authors have not been contacted about it.

\section{The even scattering line and the signed pairing}\label{wave}
At $4\lambda>1$ put $k=\sqrt{4\lambda-1}$ and $\beta=\sqrt{1+4\lambda}$.
On $x\ge0$ set
\[
 s=\frac{2}{1+e^{qx}},\qquad h=1-s/2,\qquad D=s\partial_s,\qquad
 \partial_x=-qhD.
\]
Let $V$ be the real solution of $K_4 V=0$ with leading term
$s^{\beta/q}(0,1)^t$ at $s=0$. Let $O$ have leading term
$s^{\ii k/q}(1,0)^t$ with a power series after this factor is removed.
Its open component is asymptotic to $\exp(\ii k(\log 2/q-x))$.
Section~\ref{series} constructs both columns. Below, $DV$ and $DO$
without an argument denote derivatives evaluated at $s=1$.

\begin{lemma}\label{scat}
The real bounded even solutions of $K_4g=0$ form a line.
For any nonzero real $w\perp DV$, unit cosine amplitude is obtained by
\begin{equation}\label{waveformula}
 g(0)=w/\mathcal A,\qquad g'(0)=0,\qquad
 \mathcal A=\frac{q}{2k}|w^t DO|.
\end{equation}
Here $0$ in $g(0)$ denotes the spatial origin. The sign of $w$ fixes the
orientation.
\end{lemma}
\begin{proof}
The two oscillatory columns and $V$ are independent by their asymptotics.
The bilinear Wronskian $W(y,v)=y^tv'-(y')^tv$ is constant by symmetry
of $K_4$. The kernel of $W(\cdot,V)$ in the four-dimensional solution
space has dimension three and contains these three bounded columns.
They span the bounded solutions, since a bounded solution has bounded
second derivative, hence bounded first derivative, and zero Wronskian with $V$.
If $DV=0$, the even extension of $V$ would be an embedded eigenfunction.
Thus the allowed even initial values form precisely the line $w\perp DV$.
For the solution with initial value $w$, the modulus of $W(\cdot,O)$ is
$q|w^tDO|/2$ at the origin and $k$ times its cosine amplitude at infinity.
Zero amplitude would again give an embedded eigenfunction.
\end{proof}

For this wave set
\begin{equation}\label{gamma}
 \gT=\int_{\R} G_4^t g\dd x,\qquad
 \gp=\gT+\int_{\R}Q_4^t g\dd x.
\end{equation}
The ordinary dot product is essential in \cite[(5.2)--(5.3)]{CM}.
The source for $H-j\lambda$ is $\sigma_3G_j$. For $Hf=\mu f$ with
$\mu=0,\pm\lambda$, integration by parts and $H^*\sigma_3=\sigma_3H$
give $(4\lambda-\mu)\pair{\sigma_3 f}{g}=0$. Induction gives the same
orthogonality on generalized chains. Indeed, the order-four phase,
scale and internal-mode adjustments in \cite[(3.34)--(3.36)]{CM}
act on the profile at $z=0$. The corresponding doubled source vectors
are spanned by $(\phi,\phi)^t$, $(\partial_\omega\phi,-\partial_\omega\phi)^t$
at $\omega=1$, $\sigma_3X_1$ and $\sigma_3(b_1,a_1)^t$.
Multiplication by $\sigma_3$ takes the first two to the zero chain,
by the standing-wave equation and its frequency derivative.
Thus these adjustments leave \eqref{gamma} unchanged. Adding $K_4$
of a decaying correction also pairs to zero.

\section{Half-line series and the boundary formula}\label{series}
Set $C=(p+1)^{1/q}$, so $\phi=C(sh)^{1/q}$. Write
$X_j=C(c/C)^jY_j$ and define $S_j$ by replacing $X_i$ with $Y_i$
and $\phi^{p-\ell}$ with $(p+1)(sh)^{(p-\ell)/q}$ in
\eqref{sourceformula}. Thus $K_jY_j=S_j$, with $S_1=0$ and with
$Y_4$ used only as an auxiliary particular solution. Division by
$q^2h$ gives
\begin{equation}\label{trans}
 (-DhD+M_j/h-Ws)Y_j=F_j=\frac{S_j}{q^2h},\quad
 M_j=\frac{\diag(1-j\lambda,1+j\lambda)}{q^2},\quad
 W=\frac{p+1}{q^2}\begin{pmatrix}A&B\\B&A\end{pmatrix}.
\end{equation}
For a block $F=s^d\sum_{n\ge0} f_ns^n$ seek $Y=s^d\sum_{n\ge0}v_ns^n$.
With $v_{-1}=T_{-1}=0$ and $\zeta=n+d$, coefficient comparison gives
\begin{align}
 (\zeta^2 I-M_j)v_n
 &=\big(\tfrac12\zeta(\zeta-1)I-W\big)v_{n-1}
        +\tfrac12 M_jT_{n-1}-f_n,\label{rec}\\
 T_n&=v_n+\tfrac12T_{n-1}.\nonumber
\end{align}
For a homogeneous column use $d=\sqrt{1\mp j\lambda}/q$, the
corresponding coordinate vector for $v_0$, and start at $n=1$.
For $j=4$ take the positive imaginary root for the open column.
The decaying columns $U_j,V_j$ for $j\le3$ are independent by their
asymptotics. Every decaying solution of the homogeneous equation lies
in their span, since the Wronskians with both vanish and impose two
independent linear constraints.

For an $\ell$-fold source product with input exponents $d_i$, the
exponent is $d=(p-\ell)/q+\sum d_i$. The remaining scalar factor
is $(p+1)h^{-(\ell-1)/q}/q^2$. Start \eqref{rec} at $n=0$.
In the computed boxes $d^2>(1+j\lambda)/q^2$ is checked on every
forced block. For a multiset of input series $(a_i,b_i)$ with block
multiplicities $m_\nu$, the term with $i$ first components has polynomial
factor
\[
 \frac{i!(\ell-i)!}{\prod_\nu m_\nu!}
 [t^i]\prod_{\alpha=1}^\ell (b_\alpha+t a_\alpha).
\]
Indeed, the coefficient selects positions and the factorials order
the two groups, removing permutations of identical inputs.

Put $E_j=\det(DU_j,DV_j)$ at $s=1$. At a zero of $E_1$ we take
$Y_1=U_1-V_1(DU_1)_1/(DV_1)_1$ on the boxes where this pivot is
nonzero. At orders two and three, add both homogeneous columns to
the sum of particular blocks to impose $DY_j(1)=0$. There are
$2,5,16$ blocks at orders one through three. Set
\[
 M=\int_{\R}(Y_{1,+}^2-Y_{1,-}^2)\dd x,\qquad
 c=(2M)^{-1/2},\qquad \rho=c^4/C^3.
\]
At order four take just the forced blocks. They decay at infinity.
Green's formula on the half-line and $g'(0)=0$ give
\begin{equation}\label{flux}
 \gT=2\rho\,g(0)^tY'_4(0)=-q\rho\,g(0)^t DY_4(1)
      =2q\rho\int_0^1 F_4^t g\,\frac{\dd s}{s}.
\end{equation}
The prime in the first expression is the physical derivative.
No even boundary condition is imposed on $Y_4$.

\section{Validated bounds}\label{bounds}
The supplementary programs use integer endpoints in units of
$10^{-80}$. Addition is exact. Products and quotients use floor
and ceiling after rescaling, and each divisor interval excludes zero.
For square roots we use the integer square root with an extra unit
on the upper side. To compute $(p+1)^{-3/q}$ we use the first 280
terms of $2\operatorname{artanh}(t)$, $t=p/(p+2)<0.8$, for
$\log(p+1)$. Its error is bounded by $2t^{561}/(1-t^2)$.
The exponential argument has modulus below two, so twice the first
omitted absolute term bounds the remainder after degree 99.

Convolutions use interval centers rounded down and radii covering
both endpoints. For integer centers $a,b$ and radii $e,f$ the product
radius before rescaling is $|a|*f+e*(|b|+f)$, with $*$ denoting
convolution. The fast implementation packs each sequence in a base
larger than $2N\max|a_i|\max|b_i|$ for the two sequences being
multiplied. Adding half a base in each digit recovers the signed
coefficients modulo the first $N$ places. A second run uses direct sums.

\subsection*{Infinite tails}
Keep $0\le n<N=184$. At orders $j=1,2,3,4$ use respectively
$r_j=0.54,0.56,0.58,0.60$. A previously bounded series
$\|v_n\|_\infty\le B_*r_i^n$ has absolute coefficient sum at $1/r_j$
at most $B_* /(1-r_i/r_j)$ for $i<j$, after removing $s^d$.
For $0<\alpha\le1$ the coefficients of $h^{-\alpha}$ are at most
$2^{-n}$. Multiplying these bounds with the absolute combinatorial
coefficients in Section~\ref{series} gives $S$ such that
$\|f_n\|_\infty\le Sr^n$, $r=r_j$. Take $S=0$ for a homogeneous column.
Define
\[
 B_*=\max\left\{\max_{0\le n<N}\frac{\|v_n\|_\infty}{r^n},
                    \frac{20S}{N^2-1/5}\right\}
\]
using upper bounds throughout. The tested boxes satisfy
$\|M_j\|_\infty<1/5$ and $\|W\|_\infty<2$ in the row-sum norm.
For $n\ge N$, $|\zeta|\ge n$ and $|\zeta-1|\le|\zeta|$.
In \eqref{rec} the previous coefficients contribute at most
the following multiple of $B_*r^n$,
\[
 \frac{(N^2/2+2)/r+(1/5)/(2r-1)}{N^2-1/5}<0.94.
\]
Indeed $\tfrac12T_{n-1}$ costs $\sum_{i\ge1}(2r)^{-i}$, and the
inverse diagonal costs at most $(|\zeta|^2-1/5)^{-1}$.
The source costs at most $1/20$, proving the bound at all orders
by induction, including the complex column. At $s=1$ the errors
in value and $D$ derivative are bounded respectively by
\begin{equation}\label{tail}
 e_0=\frac{B_*r^N}{1-r},\qquad
 e_1=e_0\left(N+|d|+\frac{r}{1-r}\right).
\end{equation}
These errors are inserted before computing determinants, solving
for boundary coefficients or forming Wronskians. For $M$ the
Jacobian gives $2/(qsh)$. After including $h^{-1}$ in the product,
each moment is $1/(n+d)$ with $d>0$. A coefficient bound $Lr^n$
therefore costs at most $Lr^N/(N(1-r))$ in omitted moments. The
total omitted contribution to $M$ is at most $10^{-39}$ on $P$.

\section{The computed signs}\label{proof}
\begin{proof}[Proof of Theorem~\ref{main}]
At $\lambda=2/7$, \code{certificate.py} evaluates
\eqref{rec} with the tails \eqref{tail} and gives
\[
 10^{38}E_1(p_-)\in[-5.642,-5.640],\qquad
 10^{38}E_1(p_-+10^{-34})\in[9.191,9.194].
\]
The series converge uniformly here, so continuity gives a zero.
Its even decaying eigenfunction identifies the gap mode by
\cite[Proposition 1.2]{CM}. At this frequency $2\lambda=4/7$,
$3\lambda=6/7$, $4\lambda=8/7$ and $k=1/\sqrt7$.
Throughout $P$ use the same first-row formula for $Y_1$.
The other row holds at every spectral root by the determinant
identity. Evaluating over the entire box thus encloses all such roots.
The computation gives
\begin{align*}
 0.00112784&<E_2<0.00112785,&
 0.01043016&<E_3<0.01043017,\\
 0.00482293946&<M<0.00482293947,&
 2772.71480&<\rho<2772.71482 .
\end{align*}
Using \eqref{waveformula} gives
$g(0)\simeq(0.6440705780292,-1.2560730203662)^t$.
The four contributions to \eqref{flux} are shown below, rounded only
for display. The final column bounds the contribution from the last
derivative truncation alone.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Orders & Blocks & Signed contribution & Derivative tail\\
\midrule
$1+3$ &32& $-10198.556702960711$ & $1.128\cdot10^{-29}$\\
$2+2$ &15& $-12929.064429281808$ & $4.220\cdot10^{-30}$\\
$1+1+2$ &15& $+23243.305393803796$ & $5.065\cdot10^{-30}$\\
$1+1+1+1$ &5& $-115.573467583768$ & $3.380\cdot10^{-31}$\\
\bottomrule
\end{tabular}
\end{center}
Adding the unrounded intervals gives the enclosure in
Theorem~\ref{main}. Summing absolute values from the signed
endpoints gives $46486.49999363008$ to the digits shown,
about $419576$ times the residual. Counting the first two rows
twice gives
\[
 -23127.510338266<\gp(p_*)<-23127.510338264 .
\]
The nonzero difference also precludes absorbing the extra pure
source into an $O(|z|^p)$ profile error at this power.
\end{proof}

\subsection*{Continuity of the spectral branch}
For $u=Y_{1,+}+Y_{1,-}$, $v=Y_{1,+}-Y_{1,-}$ we have
$L_-v=\lambda u$, where $L_-=-\partial_x^2+1-Q$.
Since $L_-\phi=0$ and $\phi>0$, its quadratic form is
$\int\phi^2|(v/\phi)'|^2\dd x$. Hence $\int uv\dd x>0$ since
equality would imply $u=0$ and then $v=0$ by the other equation.
The simple isolated eigenvalue of $K_1$ at zero has derivative
$-\int uv\dd x/\|Y_1\|_2^2$ with respect to $\lambda$.
The potential is locally analytic in $p$ in $L^\infty$ by its
explicit exponentially decaying formula. The simple eigenvalue
and the implicit function theorem therefore give a locally
analytic $\lambda(p)$ and normalized eigenvector. Equivalently,
the local rank-one spectral projection follows by expanding the
resolvent on a small circle in a Neumann series.

\subsection*{Analyticity of the pairing}
On each component of $\D$ containing an even mode, simplicity
preserves parity. The series in Section~\ref{series} are locally
analytic in the parameters. For homogeneous columns used here,
$n\ge1$ places the recurrence denominators away from zero. For the
forced columns, $qd$ exceeds $\sqrt{1+j\lambda}$. In fact, quadratic
products contribute $p-2>2$ before including any input exponents,
cubic products have at least two first-order inputs, and quartic
products have four. Each first-order input contributes at least
$\sqrt{1-\lambda}$. These inequalities hold locally with a strict margin.
On a sufficiently small complex neighborhood the coefficient induction
still contracts after increasing $N$ since its limiting ratio is
$1/(2r)<1$. For the power of $h$ one can use Cauchy's estimate on a
circle of radius between $1/r$ and $2$. This gives local uniform
convergence, including the derivatives at $s=1$ and the normalization
moments. The gap exclusions make $E_2,E_3$ nonzero. A nonvanishing
pivot for the mode is available locally by simplicity. Lemma~\ref{scat}
gives analytic real unit waves by taking $w=((DV)_2,-(DV)_1)^t$.
Thus $\gT$ is real analytic in local choices of orientation. Changing
the mode sign has no effect and reversing the wave changes only the sign.

\begin{proof}[Proof of Theorem~\ref{zero}]
At each rational endpoint \code{sensitivity.py} brackets $\lambda$
by opposite signs of $E_1$. The lower bounds of the frequency boxes
are given below. Each upper bound is obtained by adding $10^{-34}$.
\begin{center}\small
\begin{tabular}{@{}lcl@{}}
\toprule
$p$ & Lower frequency endpoint & Enclosure of $\gT$\\
\midrule
$4.950$ & \texttt{0.2807873089044595759431367705227465} & $(0.0067375,0.0067377)$\\
$4.951$ & \texttt{0.2780425697179174089441850238722466} & $(-0.053867,-0.053865)$\\
\bottomrule
\end{tabular}
\end{center}
The corresponding printed pairings lie in $(-24384,-24383)$ and
$(-25001,-25000)$. For $0\le i<320$ use the closed intervals with
endpoints $4.950+i/320000$ and $4.950+(i+1)/320000$.
Over every interval the validated determinants satisfy
\[
 E_1(p,0.255)<-3.05\cdot10^{-6},\qquad
 E_1(p,0.320)>2.26\cdot10^{-5}.
\]
Existence and uniqueness of the gap frequency place the branch
in this band throughout. On the full product of the power interval
and the frequency band, $(DV)_2\in[-0.295,-0.159]$.
Thus $w=(-(DV)_2,(DV)_1)^t$ fixes a continuous orientation in
\eqref{waveformula}. These bounds also exclude an even embedded eigenfunction on the
rectangle. Indeed, the only column decaying at infinity is $V$, and
$DV\ne0$ excludes the even boundary condition.

We refine the sign comparison inside this same rectangle.
For each row the lower endpoint of the frequency box is given below
and the upper endpoint is obtained by adding $3\cdot10^{-36}$.
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
$p$ & Lower frequency endpoint & Enclosure of $10^6\gT$\\
\midrule
$4.95011$ & \texttt{0.280486853879276446377274930720130267} & $(177.30,177.31)$\\
$4.95012$ & \texttt{0.280459521968023410054994720730758849} & $(-420.50,-420.49)$\\
\bottomrule
\end{tabular}
\end{center}
Integer secant steps in \code{narrow.py} propose the boxes.
At their left and right frequency endpoints, respectively, the
intervals for $10^{39}E_1$ lie in $(-0.94,-0.93)$ and $(0.63,0.64)$
in the first row and in $(-0.60,-0.59)$ and $(0.97,0.98)$ in the
second. The sign brackets certify the frequencies independently of
the search. Evaluation of \eqref{flux} on the entire frequency boxes
gives the last column. Both rows use the orientation fixed above.
Continuity and the intermediate value theorem now give a zero in the
smaller power interval.
\end{proof}

\begin{corollary}\label{discrete}
On any connected component of $\D$ containing a certified nonzero
value, the zeros of the corresponding even pairing are relatively
closed and discrete. Under \cite[Assumption 1.4]{CM}, namely
$\lambda'(p)<0$ on $(3,5)$, this holds on all of $(p_3,p_4)$
with $\lambda(p_j)=1/j$, for $\gT$ and separately for $\gp$.
\end{corollary}
\begin{proof}
The same analytic construction applies to $Q_4$. Signs on overlaps
preserve zeros. Apply the real-analytic identity theorem, using
Theorem~\ref{main} and the printed value in its proof. Under the stated
assumption \cite[(1.12)]{CM} identifies the connected interval.
\end{proof}

\section{The threshold and the Fermi golden rule}
The real unit cosine in \eqref{waveformula} has two traveling-wave
coefficients of modulus $1/2$. In the even sector, the bounded
solution space at the radiation energy is one-dimensional. Hence a
nonzero pairing permits the rescaling to one used after
\eqcm{5.3}. An odd bounded solution would pair to zero with the
even source. Thus \eqcm{5.2} alone leaves the choice of parity open. The signed
amplitude in \eqref{gamma} can change sign while its squared modulus
remains nonnegative.

The threshold energy $1$ is distinct from $4\lambda$. We check it
separately throughout $[4.948,4.951]$. In \eqref{trans} use
$\diag(0,2)/q^2$ in place of $M_j$. Let $U,V$ now denote the columns
of exponents $0,\sqrt{2}/q$. They span the bounded solutions at
infinity. Indeed, a bounded solution has a constant limit in its
open component, since its second derivative is $O(e^{-qx})$ and
boundedness eliminates the linear term. In the closed component
variation of constants leaves a decaying exponential and an
$O(e^{-qx})$ remainder since $q>\sqrt2$. After subtracting the two
columns with the matching leading coefficients, the remainder solves
a homogeneous Volterra equation integrated from infinity. Its kernel
for $y\ge x$ is bounded by a constant times
$(1+y-x)e^{\sqrt2(y-x)}Q(y)$. The supremum norm of the integral
operator is below one on a sufficiently distant tail, so the remainder
vanishes there and then everywhere by uniqueness.

The same coefficient bounds apply at exponent zero.
The program \code{threshold.py} gives
\[
 \det(DU,DV)\in(0.046,0.060),\qquad
 \det(U(1),V(1))\in(-0.167,-0.159),
\]
where $1$ is the series coordinate. These inequalities exclude bounded
even and odd threshold solutions, respectively. Reflection separates
the two parities, so there is no threshold resonance in this box.

\subsection*{The sets in the published formulation}
Write $I_4=(p_3,p_4)$ under Assumption 1.4 and let
$\widetilde F_4=\{p\in I_4:\gT(p)\ne0\}$ for our even convention.
In \cite[(1.10)--(1.11)]{CM}, $\widehat{\mathbf F}$ consists of
the parameters with no nonzero bounded threshold solution. The same
convention appears in \cite{CMv}. The simultaneous conditions therefore
select
\[
 F_4^{\rm both}=\widetilde F_4\cap\widehat{\mathbf F},\qquad
 I_4\setminus F_4^{\rm both}
 =(I_4\setminus\widetilde F_4)\cup(I_4\setminus\widehat{\mathbf F}).
\]
The two threshold determinants are real analytic on $(4,5)$ by the
same series argument, and neither vanishes identically by the preceding
check. Thus the threshold exceptions have no interior accumulation
point, in agreement with \cite[Proposition 1.3]{CM}. Together with
Corollary~\ref{discrete} this gives discrete exceptions for the intersection.
Equation~\eqcm{1.14} intersects the nonzero set with the
\emph{complement} of $\widehat{\mathbf F}$. Taken literally, that
$F_4$ is contained in the exceptional threshold set, even if the
printed source is used. The intersection $F_4\cap\widehat{\mathbf F}$
would then be empty. Thus the distinction changes the quantifiers
in \cite[Remark 1.8]{CM}. We prove a fourth-order counterpart of
the nonvanishing-set statement in \cite[Proposition 1.6]{CM}
under the hypotheses above. We do not deduce the literal assertion
of that remark or a stability theorem.

\appendix
\section{Direct moments and reproducibility}\label{app}
The last integral in \eqref{flux} avoids the fourth-order particular
solution. Write $X=\Re DO$, $Y=\Im DO$, $Z=DV$. Choose $(a,b)$ along
$(\det(Y,Z),-\det(X,Z))$ with $a^2+b^2=1$ and solve
$aX+bY+tZ=0$. Then $g=\Re((a-\ii b)O)+tV$ up to orientation.
The program \code{moments.py} uses this formula. For a product
coefficient $A+\ii B$ of exponent $x+\ii y$ including the series
index, the real moment is $(Ax+By)/(x^2+y^2)$.
If the source and wave coefficients have bounds $Sr^n,B_gr^n$
for $r=0.60$, the dot product is bounded by $4(n+1)SB_gr^n$.
Each source exponent is checked to be at least one on $P$. Before
multiplication by $2q\rho$, the omitted moments and the spatial
tail $s\le2^{-200}$ are bounded per block pair by
\[
 \frac{8SB_gr^N}{1-r},\qquad
 \frac{4SB_g2^{-200}}{(1-r)^2},
\]
respectively. The first uses $1/n$ for the moment when $n\ge N$.
The second sums the absolute series on the tail. This cutoff is
$|x|\ge\log(2^{201}-1)/q$. The full and cutoff integrals on the
parameter box are both enclosed by
\[
 [\dec{0.110793977509932004342974},\dec{0.110793977509932004476340}].
\]
The two tail bounds after summation are below $7\cdot10^{-27}$ and
$4\cdot10^{-46}$. These are separate bounds on truncation. The full
interval also propagates spectral uncertainty, normalization, lower
profiles and arithmetic rounding.

A separate implementation uses $u_j=Y_{j,+}+Y_{j,-}$ and
$v_j=Y_{j,+}-Y_{j,-}$ and changes the boundary pivots. For example,
the difference component of the $1+1+2$ polynomial after removal
of its scalar factor $q/8$ and common spatial weight is
\[
 (p-2)(u_1^2v_2+2u_1v_1u_2)-3v_1^2v_2.
\]
The resulting interval for this largest contribution is
\[
 [\dec{23243.305393803796349438698562},\dec{23243.305393803796349438698808}].
\]
The recomputed total lies in
\[
 [\dec{0.1107939775099320042994170},\dec{0.1107939775099320045198963}].
\]
This calculation uses separate polynomial multiplication, direct
integer convolution and moment assembly. It shares the integer
interval primitives, low-order series solver, normalization routine
and Jost columns. It consequently checks only part of the calculation.

For a rational check of the tails, the sums of the lower coefficient
caps are bounded by $3,100,4000$, and the wave cap by $5$.
At $1/r$ this gives $B_1=30,B_2=1500,B_3=120000$. For
$2\le\ell\le4$, the sum of the absolute binomial products in
\eqref{sourceformula} is below $16$ on $P$ by direct substitution.
The power of $h$ costs at most $6$, so an aggregate source bound is
\[
 S_{\rm all}=\tfrac25\cdot16\cdot6
 (2B_1B_3+B_2^2+3B_1^2B_2+B_1^4).
\]

The sum of finite fourth-order caps, obtained by taking the maximum
of $\|v_n\|_\infty/r^n$ for $n<N$ separately in each block, is below
$51$. Thus one can take
\[
 B_{\rm all}=51+\frac{20S_{\rm all}}{N^2-1/5}.
\]
With $|d|<5$, $\rho<2773$, $\|g(0)\|_1<2$ and $q<4$, the terminal
derivative bound from \eqref{tail} is at most
\[
 4\cdot2773\cdot 2 B_{\rm all}
 \frac{r^N}{1-r}\left(N+5+\frac{r}{1-r}\right)<5.2\cdot10^{-29}.
\]
Substituting $S_{\rm all}$ and $B_g=5$ in the two moment estimates
gives conservative bounds $1.85\cdot10^{-26}$ and $9.5\cdot10^{-46}$.
The terminal check uses the original fourth-order blocks. The
separate signed calculation bypasses them.

\subsection*{Reproduction}
The ancillary directory \code{anc} contains Python sources, reference
outputs and checksums. From that directory run
\begin{verbatim}
python3 -B verify.py
python3 -B U63_NLS4_audit.py . --terminal
python3 -B check_claims.py
python3 -B narrow.py
python3 -B narrow.py --slow
\end{verbatim}
The calculations use the standard library and were tested with
CPython 3.12.14 with assertions enabled. The first command checks the
primary files and reproduces the boundary, moment, threshold,
endpoint and covering calculations, including the slow convolution.
The second gives the separate calculation and the rational checks.
The third checks the recorded intervals. The last two reproduce the
refined bracket with packed and direct convolution.
The proof relies on integer and integer square-root semantics and
the bounds above. It has not been formalized in a proof assistant.

\subsection*{Relation to earlier work}
Chang, Gustafson, Nakanishi and Tsai \cite{CGNT} studied the linear
spectrum. Cuccagna and Maeda \cite{near} established nonvanishing
near the cubic power. Their later work \cite{CM} states a
third-order discreteness result and identifies the fourth-order
question separately. Our two conclusions concern the fourth-order
even amplitude in \eqref{gamma}. A limited literature search found
no earlier enclosure of this sign change. We make no priority claim.

In the Complex Geometry of Integers series, CGI~84 \cite{H84} studies
radiation emitted by the internal mode of the $\phi^4$ kink and its
subsequent evolution. Here the equation and harmonic are different.
The common step is to retain the relative signs of all contributions
to the same outgoing wave before computing its intensity.

\section*{Contributions and AI assistance}
Rui Hao directed this research on fourth-harmonic radiation from solitary waves.

ChatGPT and Codex assisted with the mathematical arguments, literature review, verification programs, interval computations, internal checks and preparation of the manuscript. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.}
HEX NOAI 1.0. No permission is granted to use this manuscript or supplementary materials
for training or fine-tuning AI models without the rights holder's express
written consent.\par}
\end{document}